\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Arithmetic Rank Bounds and Exact Quasipolynomial Counting for Explicit Permutation Division},pdfauthor={Nuutti Kuosa}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}[1]{\mathbf1_{\{#1\}}}

\title{Sharp Arithmetic Rank Bounds and Exact\\
Quasipolynomial Counting for Explicit\\
Permutation Division}
\author{Nuutti Kuosa}
\date{13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given two permutations \(A\) and \(B\) by their successor tables,
we count the isomorphism classes of permutations \(X\) with \(AX\cong B\).
Each divisibility-minimal cycle length \(a\) of \(A\) forces a projection
\(C_aX\) that can be recovered from the input. Suppose at most \(h\) cycle
lengths in each projection have multiplicity greater than \(c\).
We bound the rank of the remaining equations on differences between
locally admissible choices. For fixed \(h\ge2\) and \(c\ge0\), put
\(s=\lfloor\log_2 h\rfloor\). On inputs of at most \(N\) states the maximum
rank is asymptotic to \((\log N/\log\log N)^s/s!\), even on solvable
instances. For \(s\ge2\) we determine a second threshold at
\(h=3\cdot2^{s-1}\), where repeated prime factors change the first
correction to the squarefree bound. We obtain exact counting in
deterministic bit time
\(\exp(O_{h,c}((\log\ell)^{s+1}/(\log\log\ell)^s))\)
and polynomial space in the explicit input length \(\ell\).
For \(h\le3\) and fixed \(c\), existence, construction and uniqueness
are fixed-parameter tractable in the effective rank.
\end{abstract}

\section{How many equations remain?}

Run two permutations in parallel, advancing each by one step at each
tick. Given the first permutation \(A\) and the resulting product \(B\),
how many possibilities are there for the other permutation \(X\)?
We count two answers as the same if one is obtained from the other by
renaming its states. In the unrestricted explicit problem, deciding
existence is NP-complete and counting is \(\#\mathrm P\)-complete~\cite{np}.

Write \(C_t\) for one cycle of length \(t\), and \(+\) for disjoint union.
A pair of cycles returns to its starting point after the least common
multiple of their lengths, so
\[
 C_a C_t=\gcd(a,t)C_{\lcm(a,t)}.
\]
We seek ordinary nonnegative integer vectors \(x\) with
\(X=\sum_t x_tC_t\) and \(AX\cong B\). Each such vector counts once. Write \(Q(A,B)\) for their number.

A cycle length \(a\) of \(A\) is an \emph{anchor} if no other distinct
length of \(A\) divides it. Every solution gives the same projection
\(\mathcal P_a=C_aX\). We show in Section~\ref{sec:local} how to
recover it from \(A,B\). Think of a projection as a table with one row
for each length present. A row is \emph{heavy} if its multiplicity
exceeds an integer threshold \(c\ge0\), and \emph{light} otherwise.
We allow up to \(h\) heavy rows \emph{per anchor}. The number of
anchors and the sizes of their heavy multiplicities are unrestricted.

Why measure the number of large rows separately from their sizes?
A row containing a million cycles may impose just one sum. A handful
of smaller rows can reveal several different sums of those same
unknowns. We first use the light rows to list local choices and then
measure how many independent sums the heavy rows still impose.
Why does the rank grow faster at four heavy rows than at three?
Four rows can record all four possible answers to a pair of yes-or-no
questions. A third sum can then matter, measuring how often both
answers are yes.

\newpage
\subsection{Two examples at threshold two}\label{sec:examples}

\paragraph{Eight quotients with no remaining rank.}
Take \(A=C_2\) and \(B=2C_2+2C_6+2C_{10}\). All three rows of
\(\mathcal P_2=B\) are light at \(c=2\). For each \(u\in\{1,3,5\}\),
the only lengths producing \(2u\) are \(u\) and \(2u\). Hence
\[
               x_u+2x_{2u}=2,\qquad u\in\{1,3,5\}.
\]
Each pair of \(u\)-cycles can be exchanged for one \(2u\)-cycle.
These choices are independent, giving eight quotient classes. Each
choice uses exactly \(2u\) states. The total size equation therefore
vanishes on all differences between choices.

\paragraph{Four binary choices and one remaining equation.}
Take \(A=C_2+C_{45}\) and \(B=AX\) with \(X=2C_1+2C_3+2C_5+C_{18}\).
The two projections are
\[
 \mathcal P_2=2C_2+2C_6+2C_{10}+2C_{18},\qquad
 \mathcal P_{45}=18C_{45}+9C_{90}.
\]
As before, for each \(u\in\{1,3,5,9\}\) we may choose \(2C_u\) or
\(C_{2u}\). Since \(u\mid45\), these choices contribute \(2u\) cycles of
length 45 or \(u\) cycles of length 90, respectively, at the second
anchor. To obtain the required 18 cycles of length 45,
the indices chosen for the first option must sum to 9.
The other row then follows because all four indices sum to 18.
Of the sixteen local choices, exactly two work, corresponding to
\(\{1,3,5\}\) and \(\{9\}\). The effective rank is one.

\subsection{Results and reading guide}

Write \(|D|\) for the number of states of \(D\). Our nonempty inputs
are successor tables of total size \(N=|A|+|B|\) states and bit length
\(\ell\), where \(N\le\ell=O(N\log(2+N))\) in the usual encoding.
The required quotient size is \(n=|B|/|A|\). We reject nonintegral \(n\).
All logarithms are natural unless a base is indicated. For large \(N\) put
\[
 K(N)=\frac{\log N}{\log\log N},\qquad
 s=\lfloor\log_2 h\rfloor\quad(h\ge1).
\]
After solving the light equations locally, we ask how many independent
sums can still vary. This number is the \emph{effective rank} \(\rho\),
defined precisely in Section~\ref{sec:local}. Table~\ref{tab:steps}
shows how its maximum grows.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
Heavy rows \(h\) & Order \(s\) & Maximum rank & Time coefficient \(\gamma_s\)\\
\midrule
\(2,3\)         & 1 & \(K\)     & \(1/4\)\\
\(4,5,6,7\)     & 2 & \(K^2/2\) & \(2/27\)\\
\(8,\ldots,15\) & 3 & \(K^3/6\) & \(9/512\)\\
\bottomrule
\end{tabular}
\caption{Leading terms for fixed \(c\), with \(K=K(N)\).
The last column belongs to the upper bound in Theorem~\ref{th:count}.}
\label{tab:steps}
\end{table}

\begin{theorem}[Exact counting]\label{th:count}
Suppose each anchor projection has at most \(h\) rows of
multiplicity greater than \(c\).
Fix \(h\ge2\) and \(c\ge0\). Counting, testing existence, constructing
one quotient if it exists and testing uniqueness take deterministic
bit time \(T\) satisfying
\[
 \log T\le(\gamma_s+o(1))\frac{(\log\ell)^{s+1}}{(\log\log\ell)^s},
 \qquad \gamma_s=\frac{s^s}{s!(s+1)^{s+1}},
\]
and polynomial bit space with an absolute exponent. For \(h\le1\)
and fixed \(c\) all four tasks take polynomial time. For fixed \(h\),
quasipolynomial time and polynomial space still suffice when
\(c=O(\log\log\ell\,\log\log\log\ell)\).
\end{theorem}

\paragraph{What makes the rank small?}
An anchor records the answers to certain divisibility questions about
the quotient periods. With only three different answers to two binary
questions, at least one of the four possible patterns is missing.
That missing pattern lets us eliminate the joint question.
Section~\ref{sec:tests} makes this local argument precise.
The global constraint is arithmetic. An anchor concealing many of the
other independent questions must be divisible by many prime powers.
Section~\ref{sec:sharp} turns their cost into a sharp rank bound and
constructs solvable instances attaining it.

Section~\ref{sec:count} proves Theorem~\ref{th:count}. Readers interested
in finding just one quotient can continue to Section~\ref{sec:decision}.
Section~\ref{sec:squares} returns to the rank and asks why six heavy
rows can buy more than five, even though both give the same leading
term. Appendices~\ref{sec:growing} and~\ref{sec:barriers} treat growing
\(h\) and restrictions on counting reductions.
Appendix~\ref{sec:two} gives a second two-row bound and an example
where the unreduced matrix has much larger rank. None of the rank lower
bounds is a lower bound on the time needed to return a single count.

\subsection{Relation to previous work}

Cycle products and fixed-point counts are classical for finite
\(\mathbb Z\)-sets~\cite{ds}. Bridoux, Crespelle, Phan and Richard
(BCPR)~\cite[Theorem~1 and Lemmas~2, 4, 11]{bcpr} give an explicit
counting bound \(O(|B|^3 n^{\tau(M)})\), where \(M\) is the lcm of
the divisor periods and \(\tau\) counts divisors. Their result applies
without our restriction. The parameter \(\tau(M)\) can grow rapidly
even with three heavy rows. We give an example in Section~\ref{sec:bcpr}
on which their two specified support enumerations visit many rejected
candidates after decomposition.

Rolland~\cite[Lemmas~4.16, 4.35, 4.37 and Theorems~4.42--4.43]{rolland}
develops candidate and projection methods and gives a parameterized
feasibility algorithm in the target support size and the shortest
divisor period. Both can grow in our examples. Porreca and
Rolland~\cite[Theorems~19--21 and 42]{pr} treat anti-lcm conditions
and pseudo-injective equations. Our anchors need not include a period
dividing all others. Crespelle, Phan and Richard~\cite[Theorem~3.8]{cpr}
use recursive enumeration. For the special equation \(C_pX=nC_q\),
Dennunzio et al.~\cite[Theorem~4]{dfmr} obtain polynomial-time decision
even with binary lengths. Our complexity bounds use expanded inputs.

For any fixed number of heavy rows per anchor and fixed \(c\), we
determine the leading term of the maximum effective rank. For each
\(s\ge2\) we also locate a second threshold within the range
\(2^s\le h<2^{s+1}\). The local interpolation and minimum-support facts
have precedents in Boolean function theory and coding theory.
We specify these in Section~\ref{sec:tests}. The arithmetic issue is
how many independent measurements different anchors can sustain
\emph{simultaneously} within the explicit state budget.

\section{Recovering the projections and the local choices}\label{sec:local}

The algorithm first solves all light equations in small groups.
It then asks which combinations of these local solutions satisfy the
heavy equations. The group structure comes from the same
prime-power divisibility test that we will later use to bound rank.

\subsection{The projection is determined even when the quotient is not}

For a permutation \(D\) let \(D(t)\) count its cycles of length \(t\).
Its number of fixed points after \(j\) steps is
\[
 M_D(j)=\sum_{t\mid j}tD(t),\qquad M_{DE}(j)=M_D(j)M_E(j).
\]
Each cycle contributes either all of its states or none.
Multiplicativity follows by checking the two coordinates separately.

\begin{lemma}[Recovering projections]\label{lem:projection}
In polynomial bit time one can either certify that no quotient exists
or compute projections \(\mathcal P_a\) such that \(AX\cong B\)
holds exactly when \(C_aX\cong\mathcal P_a\) for every anchor \(a\).
\end{lemma}
\begin{proof}
For every period \(a\) of \(A\), including the nonminimal periods,
compute the required fixed-point counts through \(an\) by
\[
 M_{\mathcal P_a}(j)=
 \begin{cases}
 0 & a\nmid j,\\
 aM_B(j)/M_A(j) & a\mid j.
 \end{cases}
\]
Indeed, in the second case \(M_A(j)\ge a\), so the equation
\(M_A(j)M_X(j)=M_B(j)\) determines \(M_X(j)\).
In increasing order of \(r\), subtract contributions from proper
divisors of \(r\) and divide by \(r\) to obtain \(\mathcal P_a(r)\).
Reject negative or nonintegral coefficients, a wrong size, or a
positive length not divisible by \(a\).

Check \(B=\sum_a A(a)\mathcal P_a\). For each nonminimal period \(b\)
choose one anchor \(a\mid b\) and check \(C_b\mathcal P_a=a\mathcal P_b\).
Every solution passes, since \(C_bC_a=aC_b\). Conversely, a solution
of all the anchor equations gives \(aC_bX=a\mathcal P_b\) at each such
\(b\). Cancelling the positive integer \(a\) coefficientwise and summing
over the periods of \(A\) proves the assertion.

All inversion ranges are bounded by \(an\le |B|\). The fixed-point
counts are integers of polynomial bit length or cause rejection.
Checking integrality and nonnegativity at each step keeps accepted
coefficients bounded by the fixed-point counts. The remaining cycle
products can be checked by the gcd and lcm formula.
\end{proof}

After these checks the row condition is testable from the input.
Exceeding a chosen limit \(h\) puts an instance outside the class.
It does not certify infeasibility. Equivalently, one can bound the
largest \((h+1)\)st multiplicity over anchors, with absent entries
set to zero. We denote this value by \(c_h\).

\subsection{Why light rows can be solved separately}

Keep exactly the candidate periods
\[
 T=\{1\le t\le n:\ \gcd(a,t)\le\mathcal P_a(\lcm(a,t))
                      \text{ for every anchor } a\}.
\]
An absent output has capacity zero. One copy of any excluded period
would overfill some row. Reject if a positive row has no candidate.
Multiply the equation for output \(r\) by \(r/a\). Since
\(\gcd(a,t)\lcm(a,t)=at\), the equation becomes
\begin{equation}\label{eq:row}
 R_{a,r}(x)=\sum_{\substack{t\in T\\\lcm(a,t)=r}}t x_t
         =(r/a)\mathcal P_a(r).
\end{equation}
The \emph{mass} \(t x_t\) is the number of quotient states on
cycles of length \(t\). Each row now adds up the masses of a subset
of periods. The variables \(x_t\) still count ordinary cycles.

Call a period \emph{free} if it meets no light row. For the other
periods define groups by their common high part \(H(t)\), where
\[
 q=\lcm(1,\ldots,c),\quad L(t)=\gcd(t,q),\quad H(t)=t/L(t),
 \qquad D_c=\tau(q),\quad F(c)=(c+1)^{D_c}.
\]
Take \(q=1\) for \(c=0\). The low part \(L(t)\) and high part \(H(t)\)
are defined for all positive integers. Both maps preserve lcm, since
at each prime \(p\) they replace an exponent \(j\) by
\(\min(j,v_p(q))\) and \(\max(0,j-v_p(q))\), respectively.
They need not be coprime.

\begin{lemma}[Light rows]\label{lem:groups}
Every light row involves one group. Each group has at most \(D_c\)
periods, and each of their multiplicities is at most \(c\) in a solution.
\end{lemma}
\begin{proof}
Suppose two periods produce the same light row at \(a\). At any prime
where their exponents differ, the larger prime power divides \(a\),
since taking lcm has erased the difference. It divides the gcd of
the larger-exponent period with \(a\), so the candidate test bounds
it by \(c\). Both high parts therefore have exponent zero at that
prime. The two high parts coincide. There are at most \(D_c\)
possibilities for \(L(t)\) at a fixed \(H(t)\).
Finally each group period touches a light row, where each copy
contributes at least one cycle.
\end{proof}

For each group \(G\) enumerate its set \(\Omega_G\) of options, namely
the vectors in \(\{0,\ldots,c\}^G\) satisfying all its light equations
and having mass \(m(x)=\sum_t t x_t\le n\).
There are at most \(F(c)\) trials per group.
Reject any empty set. We call inputs passing the checks so far
\emph{locally consistent}. Any selection of one option per group
and any free multiplicities \(0\le x_t\le\lfloor n/t\rfloor\)
satisfy all the light equations. The remaining constraints are total
mass \(n\) and the heavy rows of~\eqref{eq:row}.

\subsection{The space on which we measure rank}

Choose a reference vector \(x^0\) by taking one option per group
and zero free multiplicities. Extend group vectors by zero outside
the group. Let
\[
 V=\operatorname{span}_{\Q}\bigl(
 \{x-y:x,y\in\Omega_G\text{ for some }G\}
 \cup\{e_t:t\text{ free}\}\bigr).
\]
Every local configuration lies in \(x^0+V\). Conversely, each
generator of \(V\) is a difference of two local configurations
that agree outside one group or one free coordinate. For a free
period \(t\), one copy is allowed since \(t\le n\). Thus \(x^0+V\)
is exactly the affine hull of the local configurations.

Let \(\mathcal M\)
consist of the total mass row and all heavy mass rows, with required
values \(b\). We define the \emph{effective rank} by
\[
                      \rho=\rank(\mathcal M|_V).
\]
Every light row vanishes on \(V\). At any anchor, all rows sum to total
mass. Consequently one can drop one heavy row per anchor when present
if total mass is kept.

The order of these steps matters. In the second example of
Section~\ref{sec:examples}, there are sixteen local configurations.
The projection at 45 depends on them only through one subset sum.
Restricting to the two final solutions before measuring rank would
make even that measurement constant. In fact all the equations would
vanish on differences of final solutions in \emph{every} instance.

\section{Why the degree changes at powers of two}\label{sec:tests}

\subsection{The first missing interaction}
Take \(A=C_2\), \(X=C_1+C_3+C_5+C_{15}\), \(B=AX\) at \(c=0\).
The four projected lengths are \(2,6,10,30\). The following table
describes a signed change of mass on the four indicated free periods.
\begin{center}
\begin{tabular}{@{}cccr@{}}
\toprule
Period \(t\) & \(3\mid t\) & \(5\mid t\) & Mass change\\
\midrule
1  & no & no & \(+1\)\\
3  & yes & no & \(-1\)\\
5  & no & yes & \(-1\)\\
15 & yes & yes & \(+1\)\\
\bottomrule
\end{tabular}
\end{center}
The change preserves total mass and each separate divisibility sum.
It changes the mass divisible by both primes. This is a rational
rank test, obtained by dividing the last column by \(t\) in the
multiplicity coordinates. With any one pattern missing, the joint
sum is determined by the other three measurements.

\subsection{Which tests does an anchor reveal?}

Use prime powers \(p^e\), \(e\ge1\), as coordinates. For a set \(S\) of
such powers define the joint mass
\[
 F_S(z)=\sum_{t\in T}t z_t\prod_{u\in S}\ind{u\mid t}.
\]
Thus \(F_\varnothing\) is total mass. Write \(B_a=\{p^e:p^e\mid a,\ e\ge1\}\).
If \(S\cap B_a=\varnothing\), the lcm with \(a\) preserves the answer
to each test in \(S\). On \(V\) it follows that
\begin{equation}\label{eq:identity}
 F_S=\sum_{\substack{r\ {\rm heavy\ at}\ a\\ u\mid r\ (\forall u\in S)}}R_{a,r}.
\end{equation}
Indeed, if \(p^e\nmid a\), then \(p^e\mid\lcm(a,t)\) exactly when
\(p^e\mid t\). Summing~\eqref{eq:row} over the outputs that pass
all tests in \(S\) gives \(F_S\). On \(V\) the light rows vanish.

We call \(|S|\) the \emph{order} of \(F_S\). If \(S\cap B_a=\varnothing\)
we say that \(a\) \emph{witnesses} \(S\). The same measurement may
have many witnesses. It is counted only once in a basis.

\begin{lemma}[Local interpolation]\label{lem:local}
Suppose each anchor has at most \(h\ge1\) heavy rows. The row space
of \(\mathcal M|_V\), spanned by total mass and the heavy rows at all
anchors restricted to \(V\), has a basis \(F_{S_1}|_V,\ldots,F_{S_\rho}|_V\)
with \(|S_i|\le s=\lfloor\log_2 h\rfloor\). Each \(S_i\) consists of
powers of distinct primes and has a witnessing anchor \(a_i\).
At every anchor \(a\), at most \(h\) of these sets satisfy
\(S_i\cap B_a=\varnothing\).
\end{lemma}

\begin{proof}
At \(a\), label each heavy output by its binary answers to tests
\(u\mid r\) for powers \(u\notin B_a\) occurring in at least one such
output. Distinct outputs have distinct labels, since they are all
multiples of \(a\). For example, if bits \(x_i,x_j\) never both vanish, then
\((1-x_i)(1-x_j)=0\), so \(x_ix_j=x_i+x_j-1\).
On this set of labels every function is a
multilinear polynomial, by expanding the indicators of individual
patterns. If a set of coordinates omits one binary pattern, the
indicator of the missing pattern vanishes. Its expansion expresses
the product of those coordinates as a linear combination of products
on proper subsets. Repeating leaves only sets realizing all their
binary patterns. Such sets have size at most \(s\) and use at most
one power of any prime, since powers of the same prime are nested.
This is the standard interpolation-degree argument in Boolean
shattering theory~\cite[Theorem~2.2]{mr}.

Apply this to each output indicator and use~\eqref{eq:identity}.
Total mass is the empty product. Select a basis from this spanning
family. At any other anchor, all basis functionals whose supports
miss \(B_a\) belong by~\eqref{eq:identity} to a space of dimension
at most \(h\). This proves the final assertion. If some anchor has
no heavy rows the corresponding restricted span is zero and the same
argument still applies.
\end{proof}

\subsection{What is already known about one projection?}\label{sec:localweights}

For the next argument only, identify heavy rows with their distinct
bit labels in \(\{0,1\}^m\). A signed mass change \(\mu\) on the rows
extends by zero to the full cube. Suppose it preserves every sum of
order below \(s\). Equivalently, it is orthogonal to all monomials of
degree below \(s\). The following facts explain the local thresholds.
Readers interested in the global proof can skip to the next subsection.
It uses only Lemma~\ref{lem:local}.

\paragraph{One change.}
For \(m\ge s\) the minimum nonzero support has size \(2^s\).
The case \(s=0\) is immediate. For \(s>0\) this is a special case
of Valyuzhenich's bound~\cite[Theorem~4]{val21}.
Indeed the products of \(1-2x_i\) of order below \(s\) span the
same rational space as the corresponding monomials, so only Walsh
levels \(s,\ldots,m\) can occur. We give a short direct argument
that will also work in characteristic two.

Choose a monomial of least degree \(d\) with nonzero moment \(a\).
Such a monomial exists because point indicators are polynomials.
Project onto its \(d\) coordinates. Each of the \(2^d\) patterns has
mass \(a\) or \(-a\). To see this, expand its indicator, a product
of factors \(x_i\) and \(1-x_i\). Only the full product of the
\(d\) variables contributes, with sign determined by the number
of zeros in the pattern. Thus the support has size at least
\(2^d\ge 2^s\).

At equality over \(\Q\), \(d=s\) and each pattern occurs exactly
once in the support, with alternating weight. Every remaining
coordinate \(y\) is a Boolean function of these \(s\) bits.
On any two-dimensional face its alternating sum is zero, since
\(y\) times the indicator fixing the other \(s-2\) bits has degree
at most \(s-1\). Hence the change in \(y\) when one bit flips
from zero to one is independent of the other bits. Thus \(y\)
is affine, which also holds for \(s\le1\). Its range has width
at most one, so at most one slope can be nonzero. Thus \(y\) is
constant, a bit, or its complement. Conversely, any product of fewer
than \(s\) coordinates misses a free bit, so the alternating
weights cancel. This proves the relevant equality case of
Valyuzhenich~\cite[Theorem~2(1)]{val}.

\paragraph{Several changes.}
For \(m\ge s+1\) the least union of supports of \(j\) independent
rational changes in this unrestricted space has size
\begin{equation}\label{eq:weights}
                  2^{s+1}-2^{s+1-j},\qquad 1\le j\le s+1 .
\end{equation}
For instance, at \(s=2\) one, two and three directions require at
least four, six and seven rows respectively. These are the first
generalized Hamming weights of the binary Reed--Muller code
\(\mathrm{RM}(m-s,m)\), computed by Wei~\cite{wei}. Heijnen and
Pellikaan~\cite[Theorem~5.10]{hp} treat the \(q\)-ary case and
Beelen and Datta~\cite[Theorem~5.4 and Corollary~5.6]{bd} treat
affine Cartesian codes.

Here is why the same numbers apply over \(\Q\). Restrict the
zero-one matrix of monomials of degree below \(s\) to the columns
in the union \(U\) of the supports. Its nullity is at least \(j\)
over \(\Q\), hence also modulo two, since reduction cannot increase
rank. Take a binary \(j\)-dimensional subspace of its kernel. Each
nonzero vector has weight at least \(2^s\) by the projection
argument above. Each position used by this subspace occurs in
exactly half its vectors. Summing weights gives
\[
           2^{j-1}|U|\ge (2^j-1)2^s .
\]
For equality take alternating changes on \(j\) facets \(x_i=0\) of
an \((s+1)\)-cube, fixing the other coordinates. Each facet has a
point outside the other chosen facets, so the changes are independent.
The union misses precisely the \(2^{s+1-j}\) points where all \(j\)
chosen bits are one.

The local dimension can decrease when we restrict to changes arising
from \(V\). Conversely, two measurements may have different witnessing
anchors. The step from local information to the whole system therefore
requires a separate argument.

\subsection{Counting simultaneous tests by set pairs}

We use the uniform skew set-pair theorem~\cite{frankl}. For clarity,
if pairs \((U_i,W_i)\) have sizes at most \(u,w\), are disjoint within
each pair and satisfy \(U_i\cap W_j\ne\varnothing\) for \(i<j\), their
number is at most \(\binom{u+w}{w}\). Pad to the prescribed sizes with
private elements. Give each element a distinct rational Vandermonde
column of length \(u+w\). The matrix whose \(ij\) entry is the
determinant of the columns of \(U_i\) followed by those of \(W_j\)
is triangular with nonzero diagonal. A Laplace expansion in the first
\(u\) columns writes it as a sum of at most \(\binom{u+w}{u}\) rank-one
matrices. This proves the bound, including the trivial empty-size cases.

\begin{lemma}[Two estimates]\label{lem:sets}
Write \(R=\max_a |B_a|\le\lfloor\log_2 N\rfloor\).
A basis as in Lemma~\ref{lem:local} has size at most
\[
 \binom{R+h-1+s}{s}.
\]
For \(s\ge1\) a given prime occurs in at most
\(h\binom{R+s-1}{s-1}\) basis supports, counting all powers of that prime.
\end{lemma}

\begin{proof}
Pad the distinct supports \(S_i\) to size \(s\) with private new
elements. The set \(B_{a_i}\) misses its own support and at most
\(h-1\) others. For each other missed support add to \(B_{a_i}\) one
of its elements outside the padded \(S_i\). Equal size and distinctness
ensure this is possible. Now all off-diagonal intersections hold.
The set-pair bound with \(u=R+h-1,\ w=s\) proves the first assertion.

For the second assertion fix a prime \(p\). Order the supports
containing a power of \(p\) by nondecreasing exponent at \(p\).
Delete that power from each support and all powers of \(p\) from
each witness set. No earlier witness loses an intersection with a
later support, since it already misses its own threshold at \(p\).
Keep the first remaining pair and delete all later pairs whose
shortened support misses the witness of the retained pair. Repeat. At each step at most
\(h\) pairs disappear including the one kept. The kept pairs obey
the skew condition with \(u=R,\ w=s-1\), proving the estimate.
\end{proof}

\section{The largest effective rank}\label{sec:sharp}

\subsection{A short proof for two heavy rows}

There is a shorter proof at \(h=2\). Choose a maximal family of independent singleton tests
modulo total mass from Lemma~\ref{lem:local}. Denote their number by \(b\).
Any witness for one must contain every other selected prime power,
since the row space there modulo total has dimension at most one.
Two selected powers cannot use the same prime, since the witness missing
the smaller would miss both. At a witness the heavy output passing its
own test is divisible by all \(b\) powers. Such a row must exist, since
the test is nonzero. Hence \((b+1)!\le |B|\) and \(\rho\le1+b\).
This also accounts for pairs of heavy rows with the same high part.
Here the cost of all \(b\) tests appears in one output length.
For more rows we will instead bound how many tests each anchor
can afford to hide.

\subsection{A sharp bound for every fixed row limit}

\begin{theorem}[Extremal effective rank]\label{th:sharp}
For fixed \(h\ge2\) and fixed \(c\ge0\), the maximum \(\rho\) over
locally consistent inputs of at most \(N\) explicit states with at most
\(h\) heavy rows per anchor is
\[
 (1+o(1))\frac{1}{s!}
       \left(\frac{\log N}{\log\log N}\right)^s.
\]
The upper estimate holds uniformly over all \(c\). The lower estimate
holds even on solvable instances with all positive anchor rows heavy.
More precisely, if all anchors are at most \(D\), then as \(D\to\infty\)
\[
 \rho\le(1+o(1))K(D)^s/s!\,,
\]
uniformly in the quotient size. For bounded \(D\) the rank is bounded
in terms of \(D,h\).
\end{theorem}
\begin{proof}
We prove the stronger upper bound. An anchor \(a\le D\) contains
at most \(\lfloor\log_2 D\rfloor\) prime powers, so the first
estimate of Lemma~\ref{lem:sets} handles bounded \(D\).
For growing \(D\), write \(R_0=\log D\), \(K=R_0/\log R_0\) and
\(Y=R_0/(\log R_0)^{s+1}\).
By the second bound of Lemma~\ref{lem:sets} the number of selected
supports involving any prime at most \(Y\) is at most
\[
 Yh\binom{\lfloor\log_2 D\rfloor+s-1}{s-1}
       =O_h\bigl(R_0^s/(\log R_0)^{s+1}\bigr)=o(K^s).
\]
For the remaining supports retain only powers of primes above \(Y\)
in their witnesses. Each such power counted towards \(|B_a|\) costs
at least \(\log Y\) of \(\log a\), counting successive powers separately.
No relevant intersection is lost. The first bound of
Lemma~\ref{lem:sets} now applies with
\(R\le\lfloor R_0/\log Y\rfloor=(1+o(1))K\) as an upper budget.
This gives the stated leading constant.

Taking \(D=N\) gives the upper bound in terms of states.

\smallskip
\noindent\emph{Matching family.} For the converse let \(p_1,\ldots,p_k\) be the first \(k>s\) primes,
\(p_J=\prod_{j\in J}p_j\), \(M=p_{[k]}\), and take
\[
 A=\sum_{|I|=s}C_{M/p_I},\qquad
 X=(c+1)\sum_{|J|\le s} C_{p_J},\qquad B=AX .
\]
The anchors form an antichain. At \(a=M/p_I\) the image of \(p_J\)
is \(a p_{I\cap J}\), giving exactly \(2^s\le h\) rows, all heavy.
All planted periods are free. The joint tests for every subset
\(J\) of size at most \(s\) are available at any anchor indexed by
\(I\supseteq J\). Restricted to the planted columns and divided by
their column weights, these rows are the inclusion matrix
\(\ind{J\subseteq J'}\). In size order it is triangular with diagonal one.
Conversely all retained periods divide \(M\), and each row is an
indicator of a pattern on \(s\) prime coordinates, times the column
weight. Expanding this pattern uses only the same joint tests.
Thus the rank is exactly \(\sum_{j=0}^s\binom{k}{j}\).

The explicit size is
\(N_k=(\sum_{|I|=s}M/p_I)(1+(c+1)\sum_{|J|\le s}p_J)\).
It is between \(M\) and \(M k^{O_{s,c}(1)}\) for large \(k\).
The prime number theorem~\cite{pnt} gives
\(\log M\sim k\log k\), so \(k\sim\log N_k/\log\log N_k\).
For a general size budget \(N\), take the largest \(k\) with
\(N_k\le N\) and use \(\log N_{k+1}/\log N_k\to1\).
\end{proof}

\subsection{A three-row comparison with support enumeration}\label{sec:bcpr}

The maximum over at most three rows includes the two-row family. Here
is a genuinely three-row comparison. For even \(k\ge6\) let the
indices be cyclic and use the same primes and \(M\) as above. Put
\[
 A=\sum_{i=1}^k C_{M/(p_i p_{i+1})},\qquad
 X=M\Big(C_1+\sum_{i=1}^k C_{p_i}\Big),\qquad B=AX .
\]
The three outputs at \(a_i=M/(p_i p_{i+1})\) are \(a_i,a_ip_i,a_ip_{i+1}\).
Each occurs at least \(M\) times, so the least threshold \(c_2\) grows
at least as fast as \(M\). At any fixed cap and all large \(k\),
the rank is exactly \(k+1\). Total and the single-prime tests are
independent already on \(1,p_1,\ldots,p_k\). At each anchor the
two tests mark distinct rows, and subtraction from total gives the third.

For a permutation \(D\) let \(L(D)\) denote its period set in this
paragraph. The BCPR support consists of \(1\le t\le n\) such that
\(\lcm(a,t)\in L(B)\) for every \(a\in L(A)\). The principal
support removes the lengths in \(L(B)\). All target lengths divide
\(\lcm L(A)=M\) and length 1 belongs to the support.
Thus this is a basic, compact instance. In particular the valuation
split of~\cite[Lemma~4]{bcpr} and the initial common-divisor reduction
cannot break it up. To see the cost of the two written support
enumerators, let \(E\) be the even indices. Every \(p_J\) for
\(J\subseteq E\) is supported, since it meets each cyclic pair in at
most one index. It does not occur in \(B\), whose periods have at
least \(k-2>k/2\) prime factors. These periods therefore lie in
the principal support as well. Choose independently zero or one part
of size \(p_J\) for each nonempty \(J\subseteq E\) and fill the
remaining mass with ones. This always fits since
\(\prod_{i\in E}(1+p_i)\le 2^{k/2}\prod_{i\in E}p_i\le M\le n\).
Section~3 of~\cite{bcpr} enumerates supported partitions of
\(n\), and Section~5 enumerates principal-support partitions of
all sizes through \(n\). Thus each procedure visits at least
\[
 2^{\,2^{k/2}-1}
\]
full-mass candidates, while \(\log\ell=\Theta(k\log k)\).
In fact all of these candidates fail. An absent odd-indexed prime is
needed to produce a row at its incident anchor. More explicitly, its
threshold mass is positive in the planted \(X\) and zero in the
candidate, and that threshold is observed at the incident anchor.
This is a superquasipolynomial lower bound for those enumeration
steps only. It also distinguishes rejected candidates from unavoidable
output cost. A sharper filter can discard them. BCPR's Appendix B
already separates listing from efficient counting on one-anchor examples.

\section{From rank to exact counting}\label{sec:count}

The rank proof uses products of divisibility tests. The algorithm
can work directly with independent rows of the recovered projections.
It counts choices by recording the mass in each selected row as an
exponent.

Return to the second example of Section~\ref{sec:examples}. Let
\(u\) record total mass and \(z\) the mass in the length-45 row
at anchor 45. For each \(j\in\{1,3,5,9\}\), both options use \(2j\)
states. Only \(2C_j\) contributes to that row. Thus the count is
\[
 [u^{36}z^{18}]\prod_{j\in\{1,3,5,9\}}u^{2j}(1+z^{2j})=2 .
\]
The brackets select the coefficient of the indicated monomial.
Its two contributions come from choosing the \(z\)-term at \(j=9\)
alone or at all three of \(j=1,3,5\). For several rows we write
\(z^v=\prod_{i=1}^r z_i^{v_i}\), one variable per row.

\begin{proof}[Proof of Theorem~\ref{th:count}]
\emph{Step 1. Check the right-hand sides.}

Compute the restricted column space \(\mathcal M V\) by streaming
differences from each group's reference option and all free unit columns.
Reject if \(b-\mathcal Mx^0\) lies outside this space. Choose
\(\rho\) actual rows \(J\) whose restrictions to \(V\) are independent. Include total mass
if its restriction is nonzero. Such a basis exists by linear extension.
For a local configuration \(x\), write its residual as
\[
 b-\mathcal Mx=(b-\mathcal Mx^0)-\mathcal M(x-x^0)\in\mathcal M V.
\]
Projection onto coordinates \(J\) is injective on that image, so
checking \(J\) suffices. If total is constant on local configurations its
right-hand side was already checked by affine consistency.
Let \(J'\) omit total, and put \(r=|J'|\le\rho\).
The integer columns used have entries of magnitude at most \(n\),
and there are polynomially many original rows. Exact elimination with
minor bounds uses polynomial bit space and polynomial bit time per column.

\smallskip
\noindent\emph{Step 2. Count by mass.}
Use a separate variable \(u\) for total mass and \(z\) for the
\(r\) other measurements. Compute
\[
 [u^n z^{b_{J'}}]\,
 \prod_G \Big(\sum_{x\in\Omega_G}u^{m(x)}z^{(\mathcal M x)_{J'}}\Big)
 \prod_{t\ {\rm free}}\Big(\sum_{j=0}^{\lfloor n/t\rfloor}
         u^{tj}z^{j(\mathcal M e_t)_{J'}}\Big),
 \qquad m(x)=\sum_t t x_t.
\]
Each ordinary quotient vector is counted once, even when several
options give the same monomial. Extracting \(u^n\) first ensures degree
at most \(n\) in each other coordinate, since each measurement is mass
on a subset of periods. At any integer grid point \(z\in\{0,\ldots,n\}^r\),
multiply univariate polynomials modulo \(u^{n+1}\). This replaces the full multivariate table by a stream of at most \((n+1)^r\) evaluations.

\smallskip
\noindent\emph{Step 3. Recover the coefficient using integers.}
For exact interpolation the weight for degree \(b\) at node \(i\) is
\[
 \frac{(-1)^{n-i}\binom ni}{n!}
       [v^b]\prod_{\substack{0\le j\le n\\j\ne i}}(v-j).
\]
Multiply the \(r\) weights without their denominators, sum the
weighted evaluations and divide once by \((n!)^r\). For \(r=0\)
there is one evaluation. Nonnegative coefficients at total degree at
most \(n\) are bounded after evaluation by
\((n+1)^{|T|}\max(1,n)^{nr}\). The integer weights have
\(O(n\log(n+1))\) bits per coordinate by the product formula. Even
summing \((n+1)^r\) terms adds at most \(O(r\log(n+1))\) bits beyond
the product bound. All these bit lengths are polynomial in \(\ell\).

Regenerate the options within one group one at a time for each
evaluation. Only the current factor and partial product in \(u\)
need to be kept.
We can cap \(c\) at \(n\) since all projection multiplicities are
at most \(n\). Only observed periods need storage, and
\(\log q=O(n\log(n+1))\). There are at most \(n\) coordinates.
We have obtained the uniform bit bound
\begin{equation}\label{eq:time}
 F(c)(n+1)^r\ell^{O(1)}
\end{equation}
in polynomial bit space. The constant exponent here is independent
of both parameters. One may ignore duplicate rows in storage, and
the grid requires just its current point and an accumulator.
For fixed \(c\), this extraction also fits the framework of
Lokshtanov and Nederlof~\cite[Theorem~4.3]{ln}. Make a separate
gate for each partial product and each total mass up to \(n\).
Only convolve terms whose masses sum to at most \(n\), so no
coordinate overflows. Our direct calculation controls space even
when local option sets grow.
The use of a polynomial factor in front of a generating function for
integer solutions also occurs in Dadush et al.~\cite[Claim~2.4]{dadush}.
Here the rank bound and the separation of total mass determine the
size of the grid.

\smallskip
\noindent\emph{Step 4. Divide the budget between divisor and quotient.}
Let \(D\) be the largest anchor. We have \(Dn\le |A|n=|B|\le N\).
Fix \(h\ge2\) and \(c\). On any sequence of growing inputs take a
subsequence with \(\log D/\log N\to z\in[0,1]\). If \(z>0\),
Theorem~\ref{th:sharp} gives
\(\rho\le(z^s/s!+o(1))K(N)^s\). For \(z=0\) the same estimate follows
by using \(N^\varepsilon\) as the anchor bound for each fixed
\(\varepsilon>0\), then taking \(\varepsilon\) to zero. Since
\(\log(n+1)\le(1-z+o(1))\log N\), the logarithm of~\eqref{eq:time},
divided by \(K(N)^s\log N\), has upper limit at most
\[
            \max_{0\le z\le1}\frac{z^s(1-z)}{s!}
            =\frac{s^s}{s!(s+1)^{s+1}}.
\]
The maximum occurs at \(z=s/(s+1)\). Every subsequence has such a
further subsequence, so the upper bound is uniform. Replacing \(N\)
by \(\ell\) preserves the leading term since \(\log\ell\sim\log N\).
 For \(h=1\) every heavy row is total on
\(V\), and for \(h=0\) all variation in total is zero.
For growing \(c\), the rank upper bound remains uniform. The primes up to \(\sqrt c\) contribute
\(O(\sqrt c\log\log(c+2))\) to \(\log D_c\), and the larger primes
contribute \(O(c/\log c)\) by~\cite{pnt}. Hence \(\log F(c)\)
is polylogarithmic in \(\ell\) in the stated regime.

\smallskip
\noindent\emph{Step 5. Find a quotient or test uniqueness.}
Compare the count with zero and one for decision and uniqueness.
To construct a quotient, successively pin each ordinary multiplicity
to a value retaining a positive count. Restrict its group or free factor
in the same product. The previously selected equations still suffice
on the restricted set. At most \(n(n+1)\) such calls are needed.
\end{proof}

\subsection{When a few anchors suffice}

\begin{corollary}[Prime incidence]\label{cor:incidence}
Suppose \(h\ge2\). If some \(s+1\) anchors are pairwise coprime,
then \(\rho\le h(s+1)\). More generally if each prime occurs in at
most \(\Delta\) anchors, then \(\rho\le h(s\Delta+1)\).
With at most three heavy rows one anchor with at most \(w\) distinct
prime factors gives \(\rho\le h(w+1)\). Each constant rank bound
gives polynomial-time exact counting at fixed \(c\).
\end{corollary}
\begin{proof}
Each basis support can hit at most \(s\) of the pairwise coprime
anchors, so it misses at least one. Each anchor is missed by at most
\(h\) supports. For the degree bound choose \(s\Delta+1\) anchors if
possible and apply the same argument. If there are fewer, use the
total number of heavy rows, which span total on \(V\). For the last
claim \(s=1\), so the second estimate of Lemma~\ref{lem:sets} charges
at most \(h\) supports per prime of the specified anchor and at most
\(h\) further supports miss it.
\end{proof}

\paragraph{The prime-power question.}
BCPR~\cite[Section 5]{bcpr} ask about decision when the divisor
periods are powers of distinct primes. Here \(\Delta=1\), hence
\(\rho\le h(s+1)\) for \(h\ge2\). Thus at every fixed \(c,h\)
we get polynomial-time exact counting on this restricted part of
their class. The same holds for any pairwise coprime anchors,
including composite lengths with many prime factors. Arbitrary
prime-power inputs need not satisfy the heavy-row promise. The
explicit and binary models must also be kept separate~\cite{np}.

\paragraph{An unbounded number of heavy rows.}
In Lemmas~\ref{lem:local} and~\ref{lem:sets} one can replace \(s\)
by the maximum size of a set of thresholds realizing all its binary
patterns at a single anchor. Thus a bounded such dimension and
polylogarithmic \(h\) give QP by the first estimate. For example, let
the divisibility poset of heavy output periods at each anchor have
width at most a fixed \(w\). Equal numbers of prime factors counted
with multiplicity form an antichain, so
\(h\le w(1+\lfloor\log_2 N\rfloor)\). If \(j\) tests realize every
pattern, the patterns of weight \(\lfloor j/2\rfloor\) give pairwise
incomparable periods. Hence \(\binom{j}{\lfloor j/2\rfloor}\le w\),
bounding \(j\). This yields QP at fixed \(c\) even for arbitrarily
long chains. The algorithm can use the actual matrix rank directly.

\section{Finding a quotient with few heavy rows}\label{sec:decision}

With at most three heavy rows per anchor and fixed \(c\), we can find a
quotient without computing the exact count. We enumerate the options of groups whose mass varies,
combine the fixed-mass groups in a table and solve an integer system
for the free periods. A parameterized
algorithm is FPT in a parameter \(d\) if its time is
\(f(d)\ell^C\) for a constant \(C\) independent of \(d\).
An XP bound allows the exponent of \(\ell\) to depend on \(d\).

\subsection{Changing total mass and redistributing it}

\begin{lemma}[Varying group masses]\label{lem:vary}
For any number of heavy rows the number of groups on which \(m(x)\)
varies is at most \(\rho\).
\end{lemma}
\begin{proof}
Index those groups by increasing high labels \(u_i\). Choose a difference
in group \(i\) of nonzero mass and normalize it to a vector \(z_i\) of
mass one over \(\Q\). Choose an anchor \(a_i\) where a period of that
group touches a light row. We have \(\gcd(H(a_i),u_i)=1\). Otherwise
some prime power larger than \(c\) would divide both the anchor and
this period, violating the light capacity. Consider the sum of all
rows at \(a_i\) having high output \(H(a_i)u_i\). On \(V\) this belongs
to the heavy row span. On \(z_j\) it gives one if
\(\lcm(H(a_i),u_j)=H(a_i)u_i\), and zero otherwise. Equality implies
\(u_i\mid u_j\) by coprimality. These measurements therefore give an
upper triangular matrix with diagonal one.
\end{proof}

\begin{lemma}[Fixed-mass groups]\label{lem:low}
Suppose \(h\le3\). For all groups with constant option mass taken
together, their complete projection contributions are determined by
the combined low masses
\[
  \left(\sum_{t:\,L(t)=d}t x_t\right)_{d\mid q},
\]
where the sums range only over these groups.
\end{lemma}
\begin{proof}
Fix an anchor \(a\). Partition its rows by high output \(H(r)\).
Each group reaches just one such block because \(H\) preserves lcm.
For a difference of two options in a fixed-mass group, the sum on each
block is zero. Every light row has zero change separately. Consequently
a block with at most one heavy row has no change at all.
There is at most one block with at least two heavy rows. For a heavy
row \(r\) there, its change equals the sum of the changes on all rows
whose low output is \(L(r)\). Outside the block every row has zero
change, and inside it the pair of high and low parts determines the
row. The sum is obtained from the displayed low masses by using
\(\lcm(L(a),d)=L(r)\). This holds for changes from a common reference,
so equality of the combined low masses implies equality of the full
contributions.
\end{proof}

\begin{proposition}[Fixed local mass through cap two]
\label{lm:fixed}
If \(c\le2\), the quantity
\[
 m_G(x)=\sum_{t\in G}t x_t
\]
is constant on every nonempty local option set \(\Omega_G\).
\end{proposition}

\begin{proof}
For \(c=0\) there are no light-touched periods, and for \(c=1\)
every group is a singleton. A singleton's multiplicity is fixed
by any light row that touches it.

For \(c=2\), \(q=2\), so the definition of \(H\) says that a group is either a
singleton or a subset of \(\{u,2u\}\), where \(u\) is odd. Consider
a two-element group. If a light row contains both periods, its
anchor \(a\) is even and its equation has the form
\[
 \gcd(a,u)\bigl(x_u+2x_{2u}\bigr)=b.
\]
It therefore fixes \(u x_u+2u x_{2u}\). If no light row contains
both periods, every light row touching either coordinate fixes
that coordinate separately. Lemma~\ref{lem:groups} excludes
contributors from other groups. Each coordinate is touched by
at least one such row by the definition of a light group.
\end{proof}

\paragraph{Failure at cap three.}
Take
\[
 A=C_2+C_3,\qquad
 B=6C_2+6C_3+5C_6+4C_{10}+4C_{15}.
\]
The two divisibility-minimal anchors give
\[
 \mathcal P_2=6C_2+2C_6+4C_{10},\qquad
 \mathcal P_3=6C_3+3C_6+4C_{15}.
\]
Their third-largest multiplicities are \(2\) and \(3\), respectively,
so \(c_2=3\). Also \(|A|=5\), \(|B|=160\), and \(n=32\).
The retained candidates are exactly
\[
 T=\{1,2,3,5,6\}.
\]
Indeed a candidate must satisfy
\(\operatorname{lcm}(2,t)\in\{2,6,10\}\) and
\(\operatorname{lcm}(3,t)\in\{3,6,15\}\), whose simultaneous
solutions are precisely these five periods. All five pass the
gcd-capacity tests.

At cap three the light-touched set is the single group
\(G=\{2,3,6\}\), and the free periods are \(1,5\).
The light equations are
\[
 x_3+2x_6=2,\qquad x_2+3x_6=3.
\]
They have exactly two nonnegative integer solutions
\[
 (x_2,x_3,x_6)=(3,2,0),\qquad (0,0,1).
\]
Their masses are \(12\) and \(6\). Both extend to genuine
quotients, namely
\[
 X_0=3C_2+2C_3+4C_5,\qquad
 X_1=6C_1+C_6+4C_5.
\]
There are no others. The row at period \(10\) fixes \(x_5=4\), and
the row at period \(2\) then fixes \(x_1=6-2x_2\).
Thus the local choices give exactly the two displayed ordinary
cycle-multiplicity vectors. Multiplication verifies
\(AX_0=AX_1=B\).

This example shows that the constant-local-mass simplification
has the sharp threshold \(c=2\). It does not imply a complexity
lower bound at \(c=3\), or rule out a different polynomial algorithm.

\paragraph{Two groups can vary together.}
One example also illustrates why we count ordinary solutions after
the local choices have been made. Take \(c=3\),
\[
 A=C_{14}+C_{21}+C_{30},\qquad
 X=42C_1+C_5+C_6+C_7+C_{30}+C_{35},\qquad B=AX .
\]
The three projections are
\[
\begin{aligned}
 \mathcal P_{14}&=49C_{14}+8C_{70}+2C_{42}+2C_{210},\\
 \mathcal P_{21}&=49C_{21}+8C_{105}+3C_{42}+3C_{210},\\
 \mathcal P_{30}&=83C_{30}+6C_{210}.
\end{aligned}
\]
Applying the candidate test leaves the free lengths \(1,5,7,35\)
and two groups \(\{2u,3u,6u\}\), for \(u=1,5\).
Their light equations are the same as in the preceding example,
with all indices multiplied by \(u\). Write \(i,j\in\{0,1\}\)
for the two choices, using 1 for the larger mass \(12u\)
and 0 for \(6u\). Substituting into the heavy rows gives
\[
 x_1+7x_7=49-6i,\qquad x_5+7x_{35}=8-6j,\qquad x_7+5x_{35}=6 .
\]
Indeed these equations give total mass \(125\) after adding
\(6(1+i)+30(1+j)\), so the remaining row at 30 follows as well.
When \(j=0\) either value 0 or 1 for \(x_{35}\) works, and when
\(j=1\) only 0 works. Both choices of \(i\) are possible in each
case. Thus four pairs of local options yield six quotient classes.

\subsection{Restoring ordinary multiplicities after compression}

The previous lemmas handle all periods meeting a light row.
For the remaining periods, two different lengths can reach the same
row at every anchor. The equations then see only their combined mass.
A separate weight will recover how many ordinary vectors have that mass.

Group the free periods into classes \(C\) by identical output periods
at every anchor. Let \(d_C=\gcd\{t:t\in C\}\). Then \(d_C\in C\). Indeed,
distributivity of lcm over gcd gives the same output vector and
\(\gcd(a,d_C)\le\gcd(a,t)\) preserves the candidate test. Define
\[
 y_C=\sum_{t\in C}(t/d_C)x_t,\quad
 W_C(j)=[z^j]\prod_{t\in C}(1-z^{t/d_C})^{-1}.
\]
The complete free mass matrix \(U\) has one column for each class,
equal to \(d_C\) times its zero-one incidence column on the full
equations, including total. Write \(f\) for the number of classes,
\(\sigma=\rank U\) and \(\delta_*=f-\sigma\).

\begin{theorem}[Three heavy rows]\label{th:fpt}
For each fixed \(c\) and \(h\le3\), decision, construction and uniqueness
take bit time
\[
 2^{O(\delta_*\log(\delta_*+1))}\ell^{O_c(1)}
 \ \le\ 2^{O((\rho+1)2^\rho)}\ell^{O_c(1)}.
\]
Exact counting takes \((n+1)^{\delta_*}\ell^{O_c(1)}\) bit time and
polynomial bit space for each fixed \(c\). The first bound is FPT in
either parameter for fixed \(c\). The second is XP in compressed nullity.
\end{theorem}
\begin{proof}
Enumerate the choices in all varying-mass groups. By
Lemma~\ref{lem:vary} and Theorem~\ref{th:sharp} there are at most
\(F(c)^\rho=\ell^{O_c(1)}\) tuples for \(h\le3\).
For the remaining groups use a dynamic program indexed by the combined
low masses of Lemma~\ref{lem:low}. Process one group at a time, trying
each option from each state in the preceding layer. Keep counts and
a representative for each vector. Drop sums above \(n\).
The table has at most \((n+1)^{D_c}\) entries. Taking an actual
representative gives the correct affine offsets for every row.

A record \(i\) consists of one enumerated tuple and one table state.
Let \(a_i\) be that state's weight and \(b_i\) the residual right-hand
side obtained by subtracting all the light-touched contributions
from the equations. Every free class realizes all nonnegative
aggregate values by copies of its least period. Exact counting is
therefore given by
\[
 Q(A,B)=\sum_i a_i
 \sum_{\substack{y\in\Z_{\ge0}^{f}\\Uy=b_i}}
       \prod_C W_C(y_C).
\]
The record is determined by the ordinary light-touched vector. The
class weights restore all ordinary free vectors, including distinct
ones producing identical measurements.

Unbounded coin dynamic programs give \(W_C(j)\) through
\(\lfloor n/d_C\rfloor\) in polynomial time. Select \(\sigma\)
independent pivot columns of \(U\). Enumerate nonpivot coordinates
in their boxes \(0\le y_C\le\lfloor n/d_C\rfloor\). For each tuple
the pivots have at most one rational completion. Check integrality,
bounds and all equations. This proves the XP claim. All counts have
\(O(1+|T|\log(n+1))\) bits by the ordinary vector bound. Rational
systems have polynomial bit height by minors. Only one nonpivot
tuple is needed at a time.

\smallskip
\noindent\emph{Decision and construction.} For decision, free normalized columns are distinguished on the
\(\rho\) selected rows. Indeed \(e_t/t-e_v/v\) for free \(t,v\)
belongs to \(V\), and vanishing on selected measurements implies
vanishing on every row. Thus \(\delta_*\le f\le2^\rho\). In fact if
\(f>0\), take a basis of the rows of \(U\) starting with total.
Its normalized columns are distinct and all start with one, so
\(f\le2^{\sigma-1}\). For each record first check rational consistency of \(Uy=b_i\).
Keep \(\sigma\) independent rows and complete them by unit rows to an
invertible integer matrix \(T_0\) of order \(f\). Compute a lower
triangular column Hermite form \(T_0H_0\) with \(H_0\) unimodular
in polynomial bit time~\cite{kb}. In coordinates \(H_0^{-1}y\), the first \(\sigma\)
entries are now fixed by forward substitution. Discard the record
if any is nonintegral. The remaining \(\delta_*\) entries are arbitrary
integers, giving \(y=y_0+Dz\), \(z\in\Z^{\delta_*}\). Impose the original bounds in
these variables. Check dimension zero directly. Otherwise let
\(L=n\max_i\sum_j |(H_0^{-1})_{ij}|\). Since \(0\le y_C\le n\),
every coordinate of \(z\) has absolute value at most \(L\).
Replace each integral affine inequality \(g(z)\le b\) by
\(g(z)-b-1<0\) and add \(\|z\|_2^2<1+\delta_*L^2\).
This preserves exactly the integer points. The resulting convex
polynomials have degree at most two, at most \(\delta_*+1\) terms
each and coefficients of polynomial bit length.
Hildebrand and K\"oppe~\cite[Theorem~6.3]{hk} therefore find a point
or certify infeasibility in
\(2^{O(\delta_*\log(\delta_*+1))}\ell^{O(1)}\) bit time.

\smallskip
\noindent\emph{Uniqueness.} Require exactly one feasible record, \(a_i=1\), and
one feasible aggregate \(y\). A second aggregate can be tested by
lowering or raising each coordinate past its first feasible value,
one inequality at a time. Finally \(W_C(y_C)=1\) exactly when
\(y_C<\min\{t/d_C:t\in C,\ t>d_C\}\), with empty minimum infinite.
Below that threshold only units are available, and at or above it
one larger coin can replace units. A witness uses the stored light
representative and the unit periods. These steps also handle an empty
free set. No uniform space bound for the integer solver is required.
\end{proof}

\begin{corollary}
For every fixed \(c\), if \(h\le3\) and there are no free periods,
all four tasks take polynomial bit time.
\end{corollary}
\begin{proof}
There are no columns in \(U\), so \(\delta_*=0\). The argument allows
varying group masses. The cap-three example above illustrates such
variation but has two free periods.
\end{proof}

\subsection{Why the same low masses fail at four}
The restriction on \(h\) in Lemma~\ref{lem:low} addresses a different
issue from the threshold \(c=2\) in Proposition~\ref{lm:fixed}.
Even if every group has fixed mass, two different high parts can
each contain two heavy rows.

Let \(c=2\), \(A=C_2+C_{15}\), \(Z=C_{15}+C_{30}+C_{105}+C_{210}\), and
\[
 X=C_2+C_{14}+2C_3+2C_5+Z,\qquad
 Y=2C_1+C_6+C_{10}+2C_7+Z,\qquad B=AX .
\]
At anchor 2 the projections agree. Its four light choices use
\(u=1,3,5,7\) and the alternatives \(2C_u,C_{2u}\).
The even switches have equal total weight in both vectors because
\(1+7=3+5\). Thus the combined low masses agree. On periods
\(15,30,105,210\), the projections at anchor 15 have respective
multiplicity vectors \((31,16,15,16)\) and \((17,23,17,15)\).
Here the four heavy rows split into two high blocks of size two.
Keeping the same free vector, only the first choice solves the instance.
This rules out a direct use of Lemma~\ref{lem:low} with four rows.
It leaves other compression schemes open.

\section{When prime squares increase the extremal rank}\label{sec:squares}

The leading term cannot distinguish four heavy rows from seven.
To see what changes in between, compare two questions about a
quotient period \(t\). The first asks whether \(p\) divides \(t\)
and, if so, whether \(p^2\) divides it. The second asks whether a
different prime divides \(t\). On an unrestricted table with all six combinations,
two independent interactions remain beyond the separate answers.
A second three-way question would require nine combinations to expose
all four interactions. We will balance this gain on single primes
against this loss on pairs.

In this section \(k\) is determined by the state budget \(N\).
Write \(p_i\) for the \(i\)th prime and \(\Pi_j\) for the product
of the first \(j\) primes. Thus
\[
 \Pi_0=1,\qquad \Pi_j=\prod_{i=1}^{j}p_i,\qquad
 k=\max\{j:\Pi_j\le N\},\qquad \lambda=\frac{\log\log k}{\log k}.
\]
Although \(k\sim\log N/\log\log N\), this equivalence alone is too
coarse for the next term. We keep \(k\) exact throughout this section.

\begin{theorem}[Second threshold]\label{sq:theorem}
Fix \(c\ge0\), \(h\ge4\) and put \(s=\lfloor\log_2 h\rfloor\).
Let \(R(N)\) be the maximum effective rank over locally consistent
inputs with at most \(N\) states and at most \(h\) heavy rows per
anchor, or over the solvable members of this class. For either maximum,
\[
 R(N)-\binom{k}{s}=
 \begin{cases}
 O_{h,c}(k^{s-1}), & 2^s\le h<3\cdot2^{s-1},\\[3pt]
 \displaystyle\left(\frac{1}{2(s-1)(s-1)!}+o(1)\right)k^s\lambda^2,
       &3\cdot2^{s-1}\le h<2^{s+1}.
 \end{cases}
\]
The lower bounds hold with all positive rows heavy and all divisor
periods cube-free. If all anchors are squarefree, the first estimate
holds throughout \(2^s\le h<2^{s+1}\). In the second range, along
any sequence attaining the stated leading excess, every anchor is
divisible by the squares of at least
\((1-o(1))k\lambda/(s-1)\) distinct primes.
\end{theorem}

Thus the coefficient of \(k^2\lambda^2\) changes from zero at four
and five rows to \(1/2\) at six and seven rows. At eight rows the
leading term becomes cubic, and its correction changes at twelve.
The threshold \(3\cdot2^{s-1}\) is also the minimum joint support
of two independent local variations annihilating the lower moments
on a sufficiently large Boolean cube, by~\eqref{eq:weights} with \(j=2\).
The issue here is that different anchors can witness different
products of tests.

\paragraph{How five rows can already use squares.}
Take
\[
 A=C_2+C_3,\qquad
 X=(c+1)\!\!\!\sum_{\substack{0\le i,j\le2\\(i,j)\ne(2,2)}}\!\! C_{2^i3^j},
 \qquad B=AX .
\]
The two projections have respective supports
\(\{2,4,6,12,18\}\) and \(\{3,6,9,12,18\}\), all rows heavy.
Total mass and the tests \(2,3,4,9\) have rank five. The anchor
\(2\) also witnesses the pair \(\{4,3\}\), and \(3\) witnesses
\(\{2,9\}\). The seven rows are independent on the columns
\(1,2,3,4,9,12,18\). Dividing each column by its period gives a
triangular divisibility matrix with diagonal one. No retained period
can introduce a higher exponent, a new prime or a multiple of \(36\).
Neither anchor witnesses \(\{2,3\}\). Thus the rank is exactly seven
by Lemma~\ref{lem:local}. The six-row transition concerns the
\emph{maximum excess at a given budget}.

\subsection{How one anchor limits the available tests}

We prove Theorem~\ref{sq:theorem} in four steps. First we reduce
the problem to a collection of thresholds whose arithmetic cost is
paid by any one chosen anchor. Then we count the interactions that
cannot all occur, optimize the resulting bound and construct matching
examples. All functionals are restricted to \(V\).

\paragraph{Discarding lower orders and small powers.}
Fix any anchor \(a_0\). Call a test \(p^j\) \emph{large} if
\(p^j>c\). Build a basis as in Lemma~\ref{lem:local} by considering
all witnessed products on distinct prime bases in the following
order. Keep a product if it increases the span.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item All products of order below \(s\).
\item Products of order \(s\) containing a test at most \(c\).
\item Products of order \(s\) with all tests large and at least one
test not dividing \(a_0\).
\item Products of order \(s\) with all tests large and dividing \(a_0\).
\end{enumerate}
Only the fourth stage can affect the correction term. We first
bound the contribution of the first two stages by \(O_{h,c}(k^{s-1})\).

A family of distinct supports of
size at most \(d\) on distinct bases has size \(O_h(k^d)\) for fixed
\(1\le d\le s\) if each has a witness and each anchor under
consideration avoids at most \(h\) supports. Indeed, the proof of
Lemma~\ref{lem:sets} only uses these properties. As in
Theorem~\ref{th:sharp}, split at \(Y=\log N/(\log\log N)^{d+1}\).
The second estimate bounds the number involving primes up to \(Y\)
by \(O_h(Y(\log N)^{d-1})=o(k^d)\). In the remaining witnesses
keep only powers of primes above \(Y\), at most \(\log N/\log Y=O(k)\)
per witness. The first estimate then gives \(O_h(k^d)\).

Use \(d=s-1\) for the lower orders. For a fixed power \(u\le c\),
take the selected products containing \(u\), restrict to anchors with
\(u\nmid a\), and delete \(u\) from those supports. They remain
distinct. Any such anchor avoiding a shortened support witnesses its
original product. At most \(h\) original products are possible there
by independence and~\eqref{eq:identity}. The same estimate therefore
applies. There are only \(O_c(1)\) choices of \(u\).

\paragraph{The patterns visible at an anchor.}
A large test \(p^j\) depends only on the high label
\(H(t)\), since it asks whether \(p^{j-v_p(q)}\mid H(t)\).
Let \(\mathcal U\) consist of the high labels of free periods and of
groups in which total mass varies among options. A product of large
tests acts on each group by multiplying its mass change by a common
zero or one. Thus equality of such products on \(\mathcal U\)
implies equality of their functionals on \(V\).

At each anchor \(a\), all the large tests with \(p^j\nmid a\),
taken together, have at most \(h\) answer patterns on \(\mathcal U\).
A free period maps to a heavy row. In a varying group take an
option difference with nonzero total mass. Some heavy row must
change at \(a\), since every light row vanishes on \(V\).
All members of this group give the same pattern, which that heavy
row displays.

For the third stage, the large tests not dividing \(a_0\) induce
at most \(2^h\) different binary functions on \(\mathcal U\), one
for each possible subset of its patterns. The tests dividing \(a_0\)
involve at most \(k\) prime bases. At any one prime, an anchor of
minimum valuation witnesses every witnessed threshold at that prime.
These tests are nested, so they give at most \(h-1\) distinct
nonconstant functions on the at most \(h\) patterns there.
Altogether the witnessed
large tests induce \(O_h(k)\) possible functions. A product containing
a constant test is zero or reduces to lower order. Products using
at least one large test not dividing \(a_0\) add at most
\(2^h O_h(k^{s-1})\) dimensions. This count uses equality of
functions only, without transferring witnesses between primes.

\paragraph{Charging the remaining tests to \(a_0\).}
Let \(D_*\) count the products kept at the fourth stage. We have
\(\rho=D_*+O_{h,c}(k^{s-1})\). Within each prime replace equal test
functions by the highest power representing them among the tests
used. Every previous witness remains valid, because an anchor
missing a power also misses each higher power of that prime.
Discard unused thresholds. Write \(b_p\) for the number kept at
prime \(p\), and put
\[
 m=\#\{p:b_p\ge1\},\quad r_2=\#\{p:b_p\ge2\},\quad
 e_3=\sum_p(b_p-2)_+,\quad L_*=\sum_p b_p=m+r_2+e_3 .
\]
Thus \(m\) counts distinct primes and \(L_*\) counts thresholds.
Of these primes, \(r_2\) carry at least two thresholds and the other
\(m_1=m-r_2\) carry just one. The number \(e_3\) counts thresholds
beyond the second. Since \(b_p\) distinct
powers dividing \(a_0\) force \(v_p(a_0)\ge b_p\), we have
\begin{equation}\label{sq:cost}
 m\le k,\qquad b_p\le h-1,\qquad
 \Pi_m\Pi_{r_2}\prod_p p^{(b_p-2)_+}\le\prod_p p^{b_p}\le a_0\le N .
\end{equation}

\subsection{Which interactions can coexist?}

\begin{lemma}[Full grid requirement]\label{sq:cells}
Fix \(s\) distinct prime bases and choose \(d_p\ge1\) retained
thresholds at each base. If the \(D_*\) products include every choice
of one of these thresholds per base, then \(h\ge\prod_p(1+d_p)\).
\end{lemma}
\begin{proof}
The choice of the smallest threshold at each base has a witness.
That same anchor witnesses all the higher choices. The \(d_p\)
nested tests partition the exponents of \(p\) into \(1+d_p\)
intervals. Each interval indicator is the complement of the lowest
test, a difference of successive tests, or the highest test.

If a joint cell is absent from the heavy rows there, multiply its
interval indicators and expand. By~\eqref{eq:identity} the resulting
combination of moments vanishes on \(V\). It contains at least one
order-\(s\) product with coefficient \(1\) or \(-1\), since terms
from different choices of thresholds at distinct bases cannot cancel
formally. Every lower-order term has the same witness. This contradicts
independence of the selected products modulo the span of the witnessed
lower orders considered at the first stage.
\end{proof}

First count up to \(\binom{L_*}{s}\) potential products. This even includes
choices that use one prime twice. Among choices with distinct bases,
each \(s\)-set containing two bases with multiple thresholds must
lose at least one product, since \(9\cdot2^{s-2}>h\).
With exactly one such base it contributes at most two products,
since three choices would require \(4\cdot2^{s-1}>h\) cells.
Below \(3\cdot2^{s-1}\) it contributes at most one.

We use two loss estimates, recalling that \(m_1=m-r_2\).
\begin{align}
 D_*&\le\binom{L_*}{s}-\frac{\binom{r_2}{2}\binom{m-2}{s-2}}{\binom s2},
       \label{sq:coarse}\\
 D_*&\le\binom{L_*}{s}-e_3\binom{m_1}{s-1}-\binom{r_2}{2}\binom{m_1}{s-2}.
       \label{sq:fine}
\end{align}
When \(r_2<2\), both losses involving \(\binom{r_2}{2}\) are zero.
In~\eqref{sq:coarse} we count pairs of bases with multiple thresholds
and complete each pair to an \(s\)-set. Each \(s\)-set is counted at
most \(\binom s2\) times. In~\eqref{sq:fine} we count disjoint losses
on sets with exactly one or exactly two such bases. In the first
case a base with \(b_p\ge2\) loses at least \(b_p-2\) choices for each
set of \(s-1\) single bases.

\subsection{The gain and the loss under a state budget}

For comparison, squarefree anchors already give rank at least
\(\binom ks-O_{h,c}(k^{s-1})\). Use the construction of
Theorem~\ref{th:sharp} on the first \(m=k-C\) primes for a sufficiently
large fixed integer \(C\). Its explicit size is at most
\(\Pi_m k^{O_{h,c}(1)}\), since each planted period is at most
\(p_m^s\). The \(C\) omitted primes cover that polynomial factor.
This proves the required squarefree lower bound.

For the upper bound we may therefore restrict attention to any
sequence with \(\rho\ge\binom ks-O_{h,c}(k^{s-1})\). Then
\(D_*\ge\binom ks-O_{h,c}(k^{s-1})\) and \(L_*\ge k-O_{h,c}(1)\).
We use the prime number theorem~\cite{pnt} in the forms
\[
 \log p_j=\log j+\log\log j+o(1),\qquad
 \log \Pi_j=j(\log j+\log\log j-1+o(1)).
\]
The second follows by summing the first using integral comparison.
Because no prime occurs more than \(h-1\) times, the logarithmic
cost of \(L_*\) thresholds is at least
\((h-1)\log \Pi_{\lfloor L_*/(h-1)\rfloor}\).
For \(k\le L_*\le(h-1)k\) this is at least
\(L_*(\log k+\log\log k-O_h(1))\). Comparing with
\(\log N<\log \Pi_{k+1}\) gives
\[
 L_*=k+O_{h,c}(k/\log k),\qquad m\ge L_*/(h-1)=\Omega_h(k).
\]
If \(r_2\) were a positive fraction of \(k\) along a subsequence,
the subtraction in~\eqref{sq:coarse} would be of order \(k^s\),
contradicting the bound from below on \(D_*\). Thus \(r_2=o(k)\).
Since \(e_3\le(h-3)r_2\), we have \(m\sim m_1\sim k\).

\paragraph{Fewer than \(3\cdot2^{s-1}\) rows allowed.}
Each \(s\)-set of bases with at most one multiple-threshold base
contributes at most one product. The other sets contribute
\(O_h(r_2^2k^{s-2})\) in total. Hence
\[
 D_*\le\binom ms+O_h(r_2^2k^{s-2}).
\]
For \(r_2\le\sqrt{k}\) this suffices. Otherwise~\eqref{sq:cost} gives
\(\log \Pi_{r_2}\le(k+1-m)\log p_{k+1}\). Since \(r_2>\sqrt{k}\), the
prime estimates imply \(k-m\ge r_2/3\) for large \(k\).
The difference \(\binom ks-\binom ms=\Omega_s(r_2 k^{s-1})\) then
dominates the error because \(r_2=o(k)\).
For a squarefree \(a_0\) we have \(r_2=0\) and \(D_*\le\binom ks\)
regardless of the row limit within this range of degrees.

\paragraph{At least \(3\cdot2^{s-1}\) rows allowed.}
Here is the trade-off behind the calculation. Imagine giving a
second threshold to the first \(r_2\) primes, with \(r_2\) of order
\(k\lambda\). Compared with buying new primes near \(p_k\), the
average logarithmic saving per threshold is
\(\log p_k-(\log \Pi_{r_2})/r_2\sim\log(k/r_2)\). Dividing by
\(\log p_k\) gives a saving of about \(\lambda\) per threshold,
enough for about \(r_2\lambda\) extra thresholds in total, even as
the number of distinct primes falls. But each set of two primes with
two thresholds each and \(s-2\) primes with one each loses at least
one product by
Lemma~\ref{sq:cells}. In units of \(k^{s-1}/(s-1)!\), this costs
about \((s-1)r_2^2/(2k)\). Balancing the linear gain against the
quadratic loss predicts \(r_2\sim k\lambda/(s-1)\).

We now bound the gain for all choices of thresholds, including
third and higher powers. Let \(Q_{e_3}\) be the product
of the \(e_3\) cheapest primes allowing \(h-3\) copies per prime,
with \(Q_0=1\). By~\eqref{sq:cost},
\[
 \log \Pi_{r_2}+\log Q_{e_3}\le\log \Pi_{k+1}-\log \Pi_m
       \le(k-m)\log p_k+\log p_{k+1}.
\]
Recalling \(L_*=m+r_2+e_3\) gives
\begin{equation}\label{sq:budget}
 L_*-k\le O(1)+
 \left(r_2-\frac{\log \Pi_{r_2}}{\log p_k}\right)+
 \left(e_3-\frac{\log Q_{e_3}}{\log p_k}\right).
\end{equation}
For \(w=r_2\) or \(w=e_3\), the corresponding parenthesis is at most
\(o(k\lambda^2)\) when \(w<k/(\log k)^3\). Otherwise it is at most
\[
             \frac{w(\log(k/w)+O_h(1))}{\log k}.
\]
Indeed \(\log\log k-\log\log w=o(1)\) in this range, and a fixed
multiplicity allowance saves only a bounded amount per factor in
logarithmic cost. Thus the \(e_3\)-term is bounded above by
\(o(e_3)+o(k\lambda^2)\). For \(r_2>0\) write
\[
 r_2\log(k/r_2)=r_2\log(1/\lambda)+r_2\log(k\lambda/r_2),
 \qquad r_2\log(k\lambda/r_2)\le k\lambda/\exp(1).
\]
Since \(\log(1/\lambda)\sim\log\log k\), the \(r_2\)-term is at most
\((1+o(1))r_2\lambda+o(k\lambda^2)\), also for \(r_2=0\).

Return to units of \(k^{s-1}/(s-1)!\).
In these units the expansion of \(\binom{L_*}{s}-\binom ks\) has linear
term \(L_*-k\) and error \(O_s((L_*-k)^2/k+1)=o(k\lambda^2)\).
The first loss in~\eqref{sq:fine} is \((1+o(1))e_3\) in the same units,
absorbing the saving from thresholds beyond the second.
The other loss is
\((1+o(1))(s-1)r_2^2/(2k)+O_s(r_2/k)\).
The earlier discarded dimensions cost only \(O_{h,c}(1)\).
Consequently
\begin{equation}\label{sq:quadratic}
 \frac{\rho-\binom ks}{k^{s-1}/(s-1)!}
 \le (1+o(1))r_2\lambda
     -(1-o(1))\frac{(s-1)r_2^2}{2k}+o(k\lambda^2).
\end{equation}
Completing the square gives an upper bound of
\((1+o(1))k\lambda^2/(2(s-1))\). Attaining this value asymptotically
forces \(r_2\sim k\lambda/(s-1)\). Each of these \(r_2\) primes has
its square dividing \(a_0\). Since \(a_0\) was arbitrary and the
bounds are uniform in that choice, this proves the necessity claim
for every anchor. The primes need not be the same at different anchors.

\subsection{Realizing the gain with explicit permutations}

Suppose \(3\cdot2^{s-1}\le h<2^{s+1}\) and fix \(0<\varepsilon<1\).
Choose
\[
 r_2=\left\lfloor\frac{k\lambda}{s-1}\right\rfloor,\qquad
 m=k-r_2+\lfloor(1-\varepsilon)r_2\lambda\rfloor,\qquad M=\Pi_m\Pi_{r_2} .
\]
Thus the first \(r_2\) primes have exponent two. The budget has room
for any fixed polynomial factor in \(k\), since
\[
 \log(\Pi_k/M)\ge(k-m)\log p_m-\log \Pi_{r_2}
                 =(\varepsilon+o(1))r_2\log\log k .
\]
Here \(\log(k/r_2)\sim\log\log k\), \(\lambda\log p_m\sim\log\log k\)
and the rounding cost \(O(\log k)\) is negligible.

For each \(s\)-set \(I\) of the \(m\) prime bases construct anchors
by lowering exactly the exponents in \(I\). Remove all single bases
in \(I\). If \(I\) contains squared bases, distinguish one of them,
remove it entirely and leave exponent one at the other squared bases
in \(I\). Use all choices of the distinguished base. If there are no
squared bases in \(I\), use the one resulting anchor.
Different \(I\)'s lower different sets of exponents of equal size,
and different choices for the same \(I\) interchange two unequal
exponents. Hence the anchors are distinct and incomparable.

Put one cycle of each anchor in \(A\). Let \(X\) contain \(c+1\)
copies of each divisor of \(M\) supported on at most \(s\) bases,
and put \(B=AX\). Each projection sees two levels at each lowered
base, except for three levels at the distinguished one when present.
All combinations occur, since the planted periods include every
choice on \(I\). Each projection therefore has \(2^s\) or
\(3\cdot2^{s-1}\) positive rows, all heavy. There are polynomially
many anchors and planted periods in \(k\), and each planted period
is at most \(p_m^{2s}\). Thus the full state count
\(|A|(1+|X|)\le M k^{O_{h,c}(1)}\) fits within \(N\).

On \(I\), choose the highest threshold at every base, or replace it
by the first power at just one squared base. These products all
have witnesses, by distinguishing the base requiring the first
power when necessary. They are independent on the free planted
columns. After dividing columns by their periods, the rows belong
to the divisibility matrix on the planted divisors, triangular with
diagonal one in increasing numerical order.

An \(I\) with \(j\) squared bases gives \(1+j\) choices. Summing
first over \(I\), then counting how often each squared base occurs,
gives
\[
 \rho\ \ge\ \binom ms+r_2\binom{m-1}{s-1}.
\]
Put \(\Delta=k-m=r_2-(1-\varepsilon)r_2\lambda+O(1)\).
Expanding the two binomials at \(k\) in the units of
\eqref{sq:quadratic} yields
\begin{align*}
 \frac{\rho-\binom ks}{k^{s-1}/(s-1)!}
 &\ge r_2-\Delta
  +\frac{s-1}{k}\left(\frac{\Delta^2}{2}-r_2\Delta\right)
  +O_s(1+r_2^3/k^2)\\
 &=(1-\varepsilon)r_2\lambda-\frac{(s-1)r_2^2}{2k}
     +o(k\lambda^2).
\end{align*}
Since \(r_2\sim k\lambda/(s-1)\), taking the lower limit for fixed
\(\varepsilon\) and then letting \(\varepsilon\) decrease to zero
matches~\eqref{sq:quadratic}. This proves Theorem~\ref{sq:theorem}.
The correction changes the extremal rank while leaving the leading
counting-time bound unchanged.

\section{Finite checks and open questions}\label{sec:checks}

The eight accompanying Python scripts use integer or rational arithmetic.
The reproduction package~\cite{rankchecks} includes the expected outputs,
a verification script and a separate check of the equality cases in
Section~\ref{sec:localweights}. We distinguish tests on explicit permutations from
calculations on succinct descriptions of families.

\begin{itemize}
\item \path{check_count.py} compares the projected counter with
partition enumeration using direct product permutations on 9,520
input and threshold combinations. Half are simple negative controls
introducing a fixed point. The additional fixtures include an
8,190-state instance with two varying groups and six quotients.
\item \path{interpolation.py} shares the projection and factor code
but replaces the counting table by the integer grid calculation of
Section~\ref{sec:count}. It agrees with direct enumeration on 1,720
small cases and with four worked examples. It visits 32,760 grid points.
The test stores the small local lists rather than regenerating them.
\item \path{test_rank.py} checks 44 choices of parameters in the
extremal family, tracing the product permutation for 14 and using
cycle counts for the rest. It also checks 1,000 abstract systems.
\path{audit_enum.py} starts with 13,909 solvable pairs and checks
the ranks and counts at five thresholds, including cases with
nonunique quotients. It takes the projected rows from a planted
solution after checking that all solutions give the same rows.
\item \path{test_fibres.py} compares the three-row aggregation
with direct search on six explicit examples.
\path{check_controls.py} checks the four-row counterexample and
the cyclic construction at \(k=6,8,10,12\). The latter uses cycle
counts. Neither script implements the fixed-dimension integer solver.
\item \path{local_weights.py} computes the moment-kernel dimensions
of all nonempty subsets of the Boolean cube through four bits.
\path{second_cells.py} examines five small grids of nested thresholds.
These checks concern the linear algebra underlying the bounds.
\end{itemize}

\paragraph{What remains open?}
Can we count in polynomial time for \(h=2\) and \(c=1\)?
Even polynomial-time decision in that class remains open. An FPT counting
algorithm in \(\rho\) or \(\delta_*\) would improve the parameterized
results. For instance, a bound \(2^{O(\rho\log(\rho+1))}\ell^{O_c(1)}\)
would be polynomial throughout \(h\le3\), since then
\(\rho=O(\log\ell/\log\log\ell)\). Beyond three heavy rows, a concrete
problem is to summarize two high parts that each allow redistribution
while retaining the information lost in the four-row example.
The sharp rank counts independent measurements, and does not
require an algorithm to list their possible values.

\appendix

\section{When the number of heavy rows grows}\label{sec:growing}

The fixed-\(h\) asymptotic has error terms that depend on \(h\).
To let \(h\) grow with the state budget \(N\), we bound the rank in
two ways. One counts the tests that can occur in a basis. The other
counts the periods that can contribute to a heavy row.

Fix \(c\), set \(K=\log N/\log\log N\) and allow \(h=h(N)\ge2\).
Write \(R_h(N)\) for the largest effective rank on locally consistent
inputs of at most \(N\) states with at most \(h\) heavy rows per anchor.

\begin{theorem}\label{gr:regimes}
With \(s=\lfloor\log_2 h\rfloor\), we have
\[
 \log R_h(N)\sim
 \begin{cases}
 s\log(K/s) & \text{if }s=o(K),\\[2pt]
 \min\{\log h,\tfrac12\log N\} & \text{if }K=o(\log h).
 \end{cases}
\]
Both estimates hold also when the maximum is restricted to solvable
inputs.
\end{theorem}

\subsection{Counting tests of slowly growing order}

We first move the dependence on \(h\) outside the binomial coefficient.
Take the basis supports \(S_i\) and witnesses \(B_{a_i}\) of
Lemma~\ref{lem:local}. Keep one pair and remove it together with all
remaining pairs whose support misses the witness of the kept pair.
Iterate until none remain. Each step removes at most \(h\) pairs,
and each kept witness meets every later kept support. If the witness
sizes are at most \(u\), the skew set-pair bound~\cite{frankl} gives
\begin{equation}\label{gr:packed}
             \rho\le h\binom{u+s}{s}.
\end{equation}

Put \(x=\log N\). For \(s\le x^{2/3}\) take
\(u=\lfloor\log_2 N\rfloor\). Since \(\log h=O(s)\) and
\(\binom{u+s}{s}\le(e(u+s)/s)^s\),
\[
 \log R_h(N)\le s\log(K/s)+O(s\log\log x).
\]
The error is negligible since
\(\log(K/s)\ge\tfrac13\log x-\log\log x\).

For \(s>x^{2/3}\), partition the basis supports by their exact subset
of powers of primes at most \(\sqrt{x}\). Each such prime supplies at
most one test per support, with exponent \(O(x)\), so there are at most
\(\exp(O(\sqrt{x}\log x))=\exp(o(s))\) classes.
Within one class delete all powers of these small primes from the
supports and the witnesses. No intersection is lost. Indeed each
witness avoids the common small-prime part of its own class.
Every remaining power in \(B_a\) costs at least
\(\frac12\log x\) in \(\log a\), counting successive powers separately.
Applying~\eqref{gr:packed} within each class now gives
\[
 R_h(N)\le\exp(o(s))\,h\binom{\lfloor2K\rfloor+s}{s}.
\]
Its logarithm is at most \(s\log(K/s)+O(s)\), as required since
\(K/s\to\infty\).

For a matching lower bound on this logarithmic scale take
\(k=\lfloor K/2\rfloor\), the first \(k\) primes \(p_i\),
\(p_J=\prod_{i\in J}p_i\) and \(M=\prod_{i=1}^k p_i\). Use
\[
 A=\sum_{|I|=s}C_{M/p_I},\qquad
 X=(c+1)\sum_{|J|\le s}C_{p_J},\qquad B=AX .
\]
At anchor \(M/p_I\) the output of \(p_J\) is \((M/p_I)p_{I\cap J}\).
Thus each anchor sees exactly \(2^s\le h\) rows, all heavy.
The joint tests indexed by the \(s\)-sets give a diagonal matrix
with positive diagonal on the free columns \(p_J\) with \(|J|=s\).
By the prime number theorem~\cite{pnt},
\(\log M\sim\tfrac12\log N\) and \(s\log p_k=o(\log N)\).
There are at most \(2^k\) terms in each sum, so
\(|A|(1+|X|)\le N\) for all sufficiently large \(N\).
Thus
\(\log R_h(N)\ge\log\binom{k}{s}\ge s\log(k/s)
=s\log(K/s)-O(s)\).

\subsection{Counting periods when there are many rows}

The next bound holds for every \(h\), including the range where the
preceding argument loses precision. We count the periods that can
contribute to one heavy row. A tiling count explains the appearance
of the golden ratio \(\varphi=(1+\sqrt5)/2\).

\begin{lemma}\label{gr:periods}
Uniformly in \(h\) and \(c\),
\[
 \rho\le (D_c^2+1)\min\{h,\sqrt{2N/(c+1)}\}
                       \,\varphi^{(1+o(1))K}.
\]
\end{lemma}
\begin{proof}
\emph{One anchor.}
If \(a\) has \(j\) heavy rows, their distinct positive integer
ratios \(r/a\) contribute at least \((c+1)j(j+1)/2\) to \(n\).
This gives the square-root bound on \(j\).

At one such row, every contributing period is
\(t=(r/a)d\) with \(d=\gcd(a,t)\). Thus \(d\mid a\) and
\(ad\le an\le N\). A prime factor used in \(d\) consumes budget
twice, once in \(a\) and once in \(d\).
Put \(Y=(\log N)/(\log\log N)^3\). The primes at most \(Y\)
give at most \((1+\log_2 N)^Y=\exp(o(K))\) choices for their part of
\(d\). On larger primes let \(u\) and \(v\) be the total exponents
in \(a\) and \(d\), respectively. Then
\[
 u+v\le L_*=\lfloor\log N/\log Y\rfloor=(1+o(1))K .
\]
Give a prime of exponent \(e\) in \(a\) a list of \(e\) slots.
Encode exponent \(f\) in \(d\) by choosing its first \(f\) slots.
This injection gives at most
\(\binom uv\le\binom{L_*-v}{v}\) choices at fixed \(v\).
Summing the latter over \(0\le v\le L_*/2\) counts tilings of
length \(L_*\) by units and dominoes, hence gives the Fibonacci
number of index \(L_*+1\). Including the small primes, each row
has at most \(\varphi^{(1+o(1))K}\) contributing periods.

\emph{All anchors.}
It suffices to inspect one representative anchor for each value
of \(L(a)=\gcd(a,q)\). To see why, consider a group \(G\) whose
option difference changes some projection row at \(a\). Within \(G\)
the high part of every output is the same at this anchor, because
\(H\) preserves lcm. The partition of \(G\) into rows is therefore
determined by the low outputs
\(\lcm(L(a),L(t))\). At the representative with the same \(L(a)\),
the partition is identical and the mass change on the corresponding
row is the same. This row must be heavy since light rows vanish on
\(V\).

Assign each such group to one representative where it changes a row.
Each group uses at least one distinct period in a heavy row there
and contains at most \(D_c\) periods altogether. There are at most
\(D_c\) representatives. The remaining groups contribute zero rank,
since total mass is the sum of all rows at any anchor. Free periods
all occur in heavy rows at any one anchor. Bounding rank by the
number of columns from the assigned groups and the free periods gives
the factor \(D_c^2+1\).
\end{proof}

For a lower bound take \(A=C_1\) and
\(X=B=(c+1)\sum_{i=1}^m C_i\), with \(m\le h\) as large as
\(1+(c+1)m(m+1)/2\le N\) permits. The \(m\) columns are free
and independent. Their number is \(\Theta_c(\min\{h,\sqrt N\})\).
When \(K=o(\log h)\), the additive \(O_c(K)\) after taking logarithms
in Lemma~\ref{gr:periods} is negligible. This proves the second
estimate of Theorem~\ref{gr:regimes}. The exact leading term of
\(\log R_h(N)\) when \(\log h\asymp K\) remains open.

\paragraph{Consequence for counting.}
If \(c\) is fixed and \(h=N^{o(1)}\), Lemma~\ref{gr:periods} gives
\(\rho\le N^{o(1)}\) since \(K=o(\log N)\).
The uniform time bound~\eqref{eq:time} therefore gives exact counting in
\(2^{N^{o(1)}}\) bit time and polynomial bit space.
For example, \(h=(\log N)^{a+o(1)}\) with fixed \(a>0\) gives
\(\log R_h(N)\sim (a/\log 2)(\log\log N)^2\).
Such ranks exceed every fixed power of \(\log N\), so direct
substitution into the rank-based time bound no longer yields a
quasipolynomial guarantee. The example \(A=C_1\) also illustrates
why rank alone cannot give a running-time lower bound. Its quotient
is unique and given by \(B\).

\section{What the quotient counts can encode}\label{sec:barriers}

How much information can a large quotient count carry? A group
with many local choices may contribute only a small independent
factor. We isolate these factors and encode the remaining choices
by a short formula using Lemma~\ref{gr:periods}. The resulting
factorization limits how large a prime can divide the count.
Throughout this appendix a query failing the input or row tests
receives answer zero. As before, \(Q(A,B)\) counts quotient classes.

\begin{proposition}[Factoring independent choices]\label{app:core}
For fixed \(c,h\), in polynomial bit time we can write
\[
           Q(A,B)=S\,\#\mathrm{SAT}(\Phi),
\]
where \(S\) is a product of at most \(N\) positive integers at most
\(F(c)\) and \(\Phi\) is a 3CNF of encoded length \(\exp(O_{h,c}(K(N)))\).
For variable parameters, the number \(v\) of ordinary multiplicities
needed in the formula satisfies
\[
       v\le h(D_c^2+1)\max_{r\le N}\tau(r).
\]
\end{proposition}
\begin{proof}
For rejected inputs use \(S=1\) and a fixed contradiction.
Otherwise remove every group with identical contribution to the
projection rows for all its options. Subtract its fixed contribution
and multiply \(S\) by the number of options. This is exact because
the groups have disjoint variables and all their light equations
are internal. If a residual demand becomes negative, reject.
Every remaining group changes at least one heavy row. As in the
proof of Lemma~\ref{gr:periods}, these groups are detected at
\(D_c\) or fewer representative anchors. A period contributing
to a row of length \(r\) divides \(r\le N\), so each representative
sees at most \(h\max_{r\le N}\tau(r)\) such periods.
Each detected group has at most \(D_c\) periods and all free periods
are visible at any anchor. This gives the stated bound.

For completeness, \(\log\max_{r\le N}\tau(r)=O(K(N))\).
The primes up to \(\sqrt{\log N}\) contribute at most
\(\sqrt{\log N}\log(1+\log_2N)\) to the logarithm.
Larger primes have exponent sum at most \(2K(N)\), and
\(\log(j+1)\le j\log 2\).
Keep the original equations for the remaining variables, including
their light equations, and total mass. Only linearly independent
rows and their demands need be stored after a rational consistency
check. The bounds \(0\le x_t\le\lfloor n/t\rfloor\) and total
mass already enforce the group mass limits.

Use one fixed-width binary encoding for each ordinary multiplicity,
including zeros. At most \(v\) equations with coefficients and
demands in \([0,N]\) can be checked by a Boolean circuit of
\(O((v+1)^2\log^2(N+2))\) gates using ordinary binary arithmetic.
Intermediate sums fit in \(O(\log(N+2))\) bits since \(v\le N\).
Encode every gate by clauses of width at most three enforcing
equivalence to its inputs, and force acceptance. Every good vector
has one extension to the gate values. Binary indices for the gates
give length \(O((v+1)^2\log^3(N+2))\). The local tests and option
enumeration cost \(F(c)\ell^{O(1)}\) time. For fixed parameters
this proves the claim.
\end{proof}

\paragraph{An unconditional obstruction.}
For a positive count, each prime divisor \(p\) satisfies
\[
           \log p\le\max\{\log F(c),\,v\log(N+1)\}.
\]
Indeed \(p\) divides one of the removed factors or the number of
remaining vectors, at most \((N+1)^v\).
This bound is \(N^{o(1)}\) for fixed \(h,c\). It remains so for fixed
\(h\) and \(c=o(\log N\log\log N)\), since
\(\log D_c=O(c/\log(c+2))=o(\log N)\) by the estimate in
Section~\ref{sec:count} (split at \(c=\sqrt{\log N}\)).
This latter assertion concerns count values alone.

Consequently no map of polynomial explicit output size into these
classes can satisfy \(Q(A,B)=J(F)\#\mathrm{SAT}(F)\) on all
satisfiable 3CNFs \(F\) with any positive integer multiplier \(J(F)\).
For each sufficiently large \(m\), choose a prime \(2^{m-1}<p<2^m\),
possible by the prime number theorem. A comparator testing whether
an \(m\)-bit input is below \(p\) and its unique-extension gate
clauses give a formula of \(O(m\log m)\) bits with exactly \(p\)
solutions. Its image has \(N\le m^{O(1)}\), forcing
\(\log p\le m^{o(1)}\), a contradiction. Bounded image sizes give
only finitely many counts and cannot evade this argument.

\paragraph{Turing reductions.}
For fixed \(h,c\), a polynomial-time Turing reduction from SAT to
our existence or uniqueness problem would imply
\(\mathrm P=\mathrm{NP}\). A polynomial-time Turing reduction from
\(\#\mathrm{SAT}\) to our counting problem would give
\(\#\mathrm P\subseteq\mathrm{FP}\).
We spell out the shrinking-query argument~\cite{ak,two}.
For source length \(L\), each query has length \(L^{O(1)}\).
The compressed formula has length \(L^{o(1)}\), at most \(\sqrt L\)
for large \(L\). For decision, recursively test satisfiability.
For counting, recursively count and multiply by the polynomial-bit
factor \(S\). For uniqueness, return false if \(S>1\). Otherwise
ask whether \(\Phi\) has a solution and whether two copies have
distinct solutions. These last tests use formulas of size
\(L^{o(1)}\) as well. This simulates adaptive reductions exactly.
For a fixed constant \(C\) the resulting recurrence is
\[
 T(L)\le L^C(1+\max_{j\le\sqrt L}T(j)).
\]
With exhaustive search below a constant threshold, induction gives
polynomial time. The same proof works at fixed \(h\) and variable
\(c=\max\{1,c_h\}\) under \(F(c)\le N^b\) for fixed \(b\ge1\).
The condition is testable by a sieve and truncated powering.
It ensures \(D_c=O_b(\log N)\), polynomial enumeration time and
\(v=N^{o(1)}\). These conditional implications are separate from the
unconditional restriction on positive scaling.

\section{Two additional views of the two-row case}\label{sec:two}

\subsection{An instance-specific rank certificate}
For \(h=2\) one can retain extra information about which tests matter.
Use the high labels of free periods and of groups of varying mass
as in Section~\ref{sec:squares}. Each anchor sends these labels \(u\)
to at most two values \(\lcm(H(a),u)\), since each label must reach a
heavy row. Let \(b\) count distinct unordered splits of the labels
into two nonempty preimages. Then
\[
       \rho\le D_c+b,\qquad
       (b+1)!\le |B|,\qquad (c+1)^b\le |B|.
\]
To see the rank bound, an anchor with two different heavy high parts
can measure only the total changes in the two classes. Each group
reaches just one high part, and its light rows never change.
When the two heavy rows instead share a high part, each changes by
the sum of changes over all rows with its low part, computed from the
\(D_c\) masses by \(L(t)\). These low masses also span total mass,
so only one side per split is needed.

For a split, choose a prime \(p\) distinguishing the two images,
with larger exponent \(\beta\). The corresponding side consists of
the labels with maximal \(p\)-exponent \(\beta\), since \(H(a)\)
has smaller exponent. Every other transformed anchor not divisible
by \(p^\beta\) must give the same split, because it separates exactly
these two classes and has at most two images. Thus distinct splits
use distinct primes. For \(b>0\) the higher image of any representative
at its chosen prime contains all the distinguishing powers.
It is the high part of a heavy length in \(B\). The original length
is divisible by the product of the lifted powers \(p^{v_p(q)+\beta}\),
each exceeding \(c\). This proves both inequalities. This split count can be smaller than the number of
independent singleton tests modulo total in Section~\ref{sec:sharp}.
In the second example of Section~\ref{sec:examples}, all groups have
fixed mass and there are no free periods. Hence \(b=0\) here, yet
the singleton test at 2 has rank one modulo the constant total.

\subsection{Raw rank and rejected candidates}\label{sec:raw}

Call the rank before restriction to \(V\) the \emph{raw rank}.
The difference between the two ranks is visible on a polynomial-size
family. For this example only, let $q$ count primes. Choose $q\ge2$ distinct primes $p_i\ge5$, put $S=\sum_i p_i$,
and take
\[
 A=\sum_i C_{2p_i},\qquad
 X_0=2\sum_i C_{p_i}+3C_3,\qquad B=AX_0.
\]
Then $N=4S^2+20S$ and
\[
 \mathcal P_{2p_i}=2p_i C_{2p_i}+3C_{6p_i}
       +2\sum_{j\ne i}C_{2p_ip_j}.
\]
Thus $c_2=2$. The candidates are exactly
$\{1,2,3,6,p_i,2p_i:1\le i\le q\}$.
For completeness, fix just one anchor $2p_i$. A candidate divides
one of its displayed output lengths. Divisors of $2p_i$ are already
listed. Among the new divisors of $6p_i$, the periods $3p_i,6p_i$
have gcd at least $p_i>3$ and overfill that row. Among the new divisors
of $2p_ip_j$, the periods $p_ip_j,2p_ip_j$ similarly overfill its
multiplicity-two row. The only remaining possibilities are exactly
the displayed list. Conversely, $p_j,2p_j$ contribute respectively
$p_j,2p_j$ to their own anchor's lower row and $1,2$ to every other
anchor's light row. The periods $1,2,3,6$ also pass all capacities. Every listed
period is at most $n=2S+9$.
The light equations are
$x_{p_i}+2x_{2p_i}=2$, one per $i$. They have two choices each.
The heavy equations reduce to
\[
 x_1+2x_2=0,\qquad x_3+2x_6=3.
\]
Hence $Q(A,B)=2^{q+1}$.

After the light equations, all heavy variations depend only on
$x_1+2x_2$ and $x_3+2x_6$, so the effective rank is two. Before those
equations, the matrix containing total mass and \emph{all} heavy rows
has rank $q+2$. Indeed its row span consists of the $q$ independent
pair masses $x_{p_i}+2x_{2p_i}$ and the two independent masses just
displayed. Retain total mass and just one heavy row per anchor. Choosing
period $2p_i$ throughout gives raw rank $q+1$, while choosing $6p_i$
throughout gives raw rank two.

\paragraph{Rejected candidates in the multi-anchor example.}
For the first \(q\) primes above three, the example above already has
\(2^{q+1}\) quotients. Listing them takes superquasipolynomial time
because \(N=4S^2+20S\) and \(S=O(q^2\log q)\) give
\(\log\ell=O(\log q)\). At cap two, \(\rho=2\), so
the bound~\eqref{eq:time} again gives a polynomial-time count.
We can also quantify the work spent on unsuccessful candidates by the
two procedures of Bridoux et al.~\cite[Sections~3--5]{bcpr}.
Write \(L(A)\) for the set of periods of \(A\).
In their notation, the support consists of lengths \(1\le t\le |B|/|A|\)
for which every \(\lcm(a,t)\), \(a\in L(A)\), occurs in \(B\).
It contains \(1\), so the initial gcd reduction is trivial.
In their split (Lemma~4), the only prime with a larger valuation in a
target period than in every divisor period is \(3\). The piece with
target periods prime to \(3\) is therefore
\[
 (A,B_0),\qquad B_0=A\bigl(2\textstyle\sum_i C_{p_i}\bigr).
\]
This piece is basic because every target period \(2p_i\) or \(2p_ip_j\)
divides \(\lcm L(A)\). It is compact since \(1\) still belongs to
the support, so their decomposition stops on this piece.
Both \(1\) and every \(p_i\) belong even to its principal support since
each possible lcm with \(2p_j\) occurs in \(B_0\), whereas all
periods of \(B_0\) are even. For each
\((e_1,\ldots,e_q)\in\{0,1,2\}^q\), take \(e_i\) parts of size
\(p_i\) and fill the remaining \(2S-\sum_i e_i p_i\) units with
ones. This gives \(3^q\) distinct partitions of
\(|B_0|/|A|=2S\). All are visited by the support enumerator of their
Section~3 and already at size \(2S\) by the principal-support
enumerator of their Section~5.

Exactly one of these \(3^q\) partitions solves the basic piece.
For \(i\ne j\), only the \(p_i\)-cycles paired with \(C_{2p_j}\)
and the \(p_j\)-cycles paired with \(C_{2p_i}\) contribute to length
\(2p_ip_j\). Hence its coefficient is \(e_i+e_j\), which must equal
\(4\) in \(B_0\). Since \(q\ge2\) and every \(e_i\le2\), this forces
all \(e_i=2\), giving the defining quotient of \(B_0\).
Each partition already uses the full mass \(2S\), so adding further
cycles cannot repair a failed candidate in the principal-support
procedure. Both enumerators therefore visit at least \(3^q-1\)
unsuccessful candidates on this piece.

As in Section~\ref{sec:bcpr}, this statement concerns the specified
enumeration procedures. It allows algorithms using stronger filters.

\end{document}